\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{014}
\newcommand{\PLversion}{1.0.5}
\DeclareMathSizes{10}{10}{8}{7}
\DeclareMathSizes{10.95}{10.95}{8}{7}
\ifdefined\XeTeXversion\else
  \IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\fi
\ifdefined\XeTeXversion
\newcommand{\PLpaint}[2]{#2}
\newcommand{\PLbox}[2]{\begingroup\setbox0=\hbox{\kern\fboxsep #2\kern\fboxsep}%
\rlap{\PLpaint{#1}{\vrule width\wd0 height\ht0 depth\dp0}}\box0\endgroup}

\else
\usepackage{xcolor}
\let\PLbox\colorbox
\let\PLpaint\textcolor
\definecolor{sea}{HTML}{185B61}
\definecolor{hot}{HTML}{AA3926}
\definecolor{ice}{HTML}{F1F4F5}
\fi
\hypersetup{pdftitle={Progression Bounds for Dihedral Difference Bases and the Case of Order 242},pdfauthor={Troy Valiyaparampil},
  pdfsubject={Progression lengths for the two exponent sets in a dihedral difference basis and the coset restriction at order 242.},
  pdfkeywords={difference bases, dihedral groups, cyclic gaps, arithmetic progressions, MSC 05B10, 11B13, 20D60}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\D}{\Delta}
\title{Progression Bounds for Dihedral Difference Bases\\and the Case of Order 242}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{19 December 2026}
\newcommand{\datatitle}[2]{\par\smallskip\refstepcounter{table}\label{#1}%
  \noindent{\normalfont\small\textbf{Table~\thetable.} #2\par}\smallskip}
\newcommand{\figtitle}[2]{\par\smallskip\refstepcounter{figure}\label{#1}%
  \noindent{\normalfont\small\textbf{Figure~\thefigure.} #2\par}\medskip}
\newcommand{\PLat}[3]{\put(#1,#2){\makebox(0,0){#3}}}
\newcommand{\PLdot}[4]{\put(#1,#2){\PLpaint{#3}{\circle*{#4}}}}
\newcommand{\PLbar}[5]{\put(#1,#2){\PLpaint{#5}{\rule{#3pt}{#4pt}}}}
\begin{document}
\maketitle
\begin{abstract}
A difference basis is a subset of a finite group whose quotients cover
the group. In the dihedral group of order 242, the minimum size is 23
or 24. It is 24 when the rotation exponents form a coset of the
order-eleven subgroup. At square rotation order $p^2$ for integers
$p\ge11$, a basis of size $2p+1$ with either part enclosed by a
unit-step progression must leave at least
$(p-3\lfloor\sqrt p\rfloor-7)/4$ positions in that progression unused.
The mixed-sum count forces certain rotation differences to span
two consecutive gaps. At order 242 this gives six explicit
progression-length bounds for putative bases of size 23.
\end{abstract}
\PLsubjects{difference bases, dihedral groups, cyclic gaps, arithmetic progressions}{05B10, 11B13, 20D60}

\section{The size question}

Write \(D_{2n}\) for the dihedral group of order \(2n\) and \(\D(G)\)
for the least size of \(S\) with \(SS^{-1}=G\). Banakh and Gavrylkiv
proved \(2\sqrt n\le\D(D_{2n})\le2\D(\Z/n\Z)\) and computed the values
through order 80 \cite[Corollary~3 and Table~2]{BG}. For \(n=p^2\)
with \(p\) an odd prime, cyclic factorization and Hoffman's transversal
argument \cite{Hoffman} yield Problem 007's bound \(2p+1\), attained
at \(p=7\) \cite{PL7}.

\begin{theorem}\label{order}
For the dihedral group of order 242,
\[
                  23\le\D(D_{242})\le24.
\]
Among difference bases whose rotation exponents form an entire coset
of $11\Z/121\Z$, the least size is 24.
\end{theorem}

An explicit basis attaining the upper bound has the eleven rotations
with exponents in $11\Z/121\Z$ and thirteen reflections with exponents
\[
              4,22,23,28,31,35,43,57,63,73,79,80,82 .
\]
Section~\ref{sec:finite} proves the coset minimum.
Section~\ref{sec:gaps} treats both components of arbitrary bases.

\section{Exponents in a short progression}\label{sec:gaps}

A unit-step progression in \(\Z/n\Z\) is \(c+u\{0,\dots,m-1\}\),
with \(u\) invertible and \(1\le m\le n\). If it encloses a component
of size \(a\), it has \(h=m-a\) holes. For a fixed basis, fewer holes mean less overlap
among translates, although the differences force many overlaps.

\begin{theorem}\label{span}
Let $p\ge11$ be an integer and let $S$ be a difference basis of
size $2p+1$ in $D_{2p^2}$. Every unit-step progression enclosing either
component satisfies
\[
                   p\le 4h+3\lfloor\sqrt p\rfloor+7.
\]
More explicitly, if $t$ is a positive integer and $p\ge36t^2$, then
$tp\le4th+p$. In particular $\liminf h/p\ge1/4$ along any such
sequence with $p\to\infty$.
\end{theorem}

\begin{theorem}\label{finite}
For a difference basis of size 23 in $D_{242}$, the cardinality $a$
of either component and the length $m$ of any enclosing unit-step
progression satisfy the following bounds.
\[
\begin{array}{c|rrrrrr}
   a & 9 & 10 & 11 & 12 & 13 & 14 \\
   \hbox{lower bound on }m & 11 & 12 & 13 & 15 & 18 & 25
\end{array}
\]
These are all possible component sizes allowed by the mixed-sum count.
\end{theorem}

\datatitle{tab:span}{Necessary lengths at order \(242\) for a putative basis of size \(23\).}

\subsection*{Covering sums and differences}
Put $R=\Z/n\Z$. With one exponent set negated if required by the
choice of group generators, the reflection and rotation conditions are
\[
                 A+B=R,\qquad (A-A)\cup(B-B)=R.
\]
These conditions are symmetric in $A,B$. Translating either set or
applying the same unit multiplier to both preserves them. We can
therefore take the enclosed component as $A\subseteq[0,m-1]$.
Write $a=|A|$, $b=|B|$ and $e=ab-n$. Every residue occurs among
the mixed sums, so $e\ge0$.

List $B$ in cyclic order, with positive clockwise gaps $g_i$ including
the gap across zero. The intervals $y+[0,m-1]$ with $y\in B$ cover $R$,
so $g_i\le m$. On the unwrapped arc, consecutive length-$m$ intervals
share $d_i=m-g_i$ positions (Figure~\ref{fig:gaps}). Hence
\[
            \sum_i d_i=bm-n=bh+e,\qquad
            \sum_i(d_i+d_{i+1})=2(bh+e).                 \tag{1}
\]
Consider four distinct consecutive centers on a clockwise arc of length
at most $k<n$. Starting at the first center, their translates of $A$
lie in positions $0$ through $k+m-1$. They occupy at most $k+m$
residues. The other $b-4$ translates contribute at most $(b-4)a$,
giving $n\le k+m+(b-4)a$ and hence $4a\le k+m+e$.

Now take an integer $k$ satisfying
\[
               m<k\le n-m,\qquad k+m+e<4a.             \tag{2}
\]
The first condition puts $k$ outside $A-A$, whose residues come from
$[-(m-1),m-1]$. Hence two centers of $B$ have clockwise difference $k$.
One gap is too short. An arc of at least three gaps would contain the
four centers excluded by the second condition. The arc therefore
comprises exactly two consecutive gaps, so $2m-k=d_i+d_{i+1}$ for
some $i$.
Counting differences according to their order in a sequence also
appears in classical Sidon-set bounds \cite[\S2]{BFR}. Here the
coverage of the mixed sums forces the order to equal two.

\begin{figure}[!htb]
\centering\small
\setlength{\unitlength}{1pt}
\begin{picture}(448,87)
\PLat{114}{80}{Three clockwise translates, unwrapped}
\PLat{350}{80}{One hole in the enclosure of \(A\)}
\PLat{49}{64}{\(g_i=9\)}
\PLat{117}{64}{\(g_{i+1}=8\)}
\PLbar{13}{53}{136}{.5}{sea}
\multiput(13,50)(72,0){2}{\PLbar{0}{0}{.6}{6}{sea}}
\PLbar{149}{50}{.6}{6}{sea}
\PLbar{9}{40}{96}{9}{sea}
\PLbar{81}{27}{96}{9}{sea}
\PLbar{145}{14}{96}{9}{sea}
\PLbar{81}{40}{24}{9}{hot}\PLbar{81}{27}{24}{9}{hot}
\PLbar{145}{27}{32}{9}{hot}\PLbar{145}{14}{32}{9}{hot}
\PLat{125}{3}{\(k=17,\qquad 2m-k=3+4\)}
\PLbar{268}{45}{165}{.5}{sea}
\multiput(268,45)(15,0){5}{\PLdot{0}{0}{sea}{5}}
\multiput(358,45)(15,0){6}{\PLdot{0}{0}{sea}{5}}
\PLat{343}{45}{\PLpaint{hot}{\(\bigcirc\)}}
\PLat{268}{33}{\(0\)}\PLat{343}{33}{\(5\)}\PLat{433}{33}{\(11\)}
\PLat{350}{13}{\(m=12,\quad a=11,\quad h=1\)}
\end{picture}
\figtitle{fig:gaps}{With starts \(0,9,17\) the length-\(12\) intervals overlap in
\(3\) and \(4\) positions (red). The open circle marks an unused position of
the progression. The illustration is local, before the global deficit count.}
\end{figure}

\subsection*{Summing the forced deficits}
Assume first that $3m\le n$ and put $u=\max(0,3m+e-4a)$.
For each integer $u<j<m$, the choice $k=2m-j$ satisfies (2).
The entries $d_i+d_{i+1}$ therefore include every such $j$. Summing
$0,\ldots,m-1$ and using (1) gives
\[
                 m^2\le u(u+1)+m+4(bh+e).               \tag{3}
\]
When $u\ge m-1$ the same inequality follows from the empty requirement.
For any $m$ the internal differences of $A$ realize at most $2m-1$
values, and the nonzero differences of $B$ have at most $b(b-1)$
ordered representations. Consequently
\[
                      n\le 2m-1+b(b-1).                 \tag{4}
\]

At $n=121$, the integers $a+b=23$ and $ab\ge121$ give precisely
$9\le a\le14$. Substituting $e=ab-121$ in (3)--(4) and checking
$a\le m<25$ gives Table~\ref{tab:span} and proves Theorem~\ref{finite}.
Every tested length satisfies
$3m\le121$. For instance $a=14$ gives $b=9$, so (4) already
requires $121\le2m-1+72$, or $m\ge25$. For $a=11,m=12$ one has
$b=12$, $h=1$ and $e=11$. Condition (2) forces the clockwise
differences $13\le k\le20$ to come from two gaps. Figure~\ref{fig:gaps} illustrates \(k=17\). The deficit sums
$2m-k$ are the eight distinct values $4,\ldots,11$. These values total
60, but (1) gives a total of only $2(12\cdot1+11)=46$ over all
consecutive gap pairs. Thus $m=12$ is impossible in this case.

For general $p$ the two sizes are $p-r$ and $p+1+r$ in some order,
where $r\ge0$ and $r(r+1)\le p$. In particular
$e=p-r(r+1)\le a$ and $u\le3h$. When $3m\le p^2$, (3) implies
\[
                  m^2\le4(bh+e)+m+3h(3h+1).            \tag{5}
\]
Let $d=\max(b-a,0)$. We claim that $a\le4h+d+6$. Otherwise
$4h<a$ and $8h^2\le2ah$. Expanding (5) with $m=a+h$ then gives
$a^2\le4bh+6a$. But $4h+d+6<a$ implies
$(a+d)(4h+d+6)<a(a+d)$, whence $4bh+6a<a^2$. This contradiction
yields $p\le4h+3r+7$ for either choice of the enclosed component.
If $3m>p^2$, the same bound follows directly from $a\le2p+1$ and
$p\ge11$. Finally $r\le\lfloor\sqrt p\rfloor$. If $36t^2\le p$,
then $6tr\le p$ and $14t\le p$, so $3tr+7t\le p$. Multiplication
by $t$ proves the remaining assertion of Theorem~\ref{span}.

\section{The order-eleven subgroup}\label{sec:finite}

Translate the rotation exponents to $H=11\Z/121\Z$. For a basis
of size 23 the twelve reflection exponents must meet all eleven
$H$-cosets. Exactly one residue class occurs twice. Translate it to
residue zero and send one of its two entries to zero. Their difference
is $11v$ with $v$ a unit modulo eleven. Scaling by a unit sends the
second entry to 11. A further unit congruent to one modulo eleven
sends the representative in residue one to 1 and fixes 0 and 11.
Thus it suffices to consider
\[
   B=\{0,11,1\}\ \cup\ \{i+11x_i:2\le i\le10\},
          \qquad x_i\in\{0,\ldots,10\}.                 \tag{6}
\]
A basis would need every residue outside $H$ in $B-B$. For each
of the five residue differences $1,\ldots,5$ modulo eleven, all eleven
lifts must occur. The opposite five differences follow by negation.
This is a covering condition with repeated differences allowed.
Hoffman's obstruction for a perfect transversal and the eleven-mark
modular Golomb ruler exclusions impose different multiplicities
\cite{Hoffman,BS}.

The finite proof partitions (6) by the first four digits. For each
of the $11^4$ prefixes, a bit position represents one of the $11^5$
suffixes. Each required lift gives a mask of suffixes that realize it
as an ordered difference. A normalized basis must have its bit in every
one of the 55 masks. Lean checks that the final intersection is empty
for every prefix and proves that every physical candidate has the
normalized form. An independent program prunes a prefix only after it
has spent more repetitions in a residue class than full coverage permits.
A second check enumerates first-difference sequences. Both exclude
coverage at eleven and recover solutions at seven.

For the 24-element construction in Theorem~\ref{order}, the checked
quotients give all 242 elements directly. The lower bound 23 follows
from Problem 007. The argument above excludes this last size in the
coset class, proving its exact minimum.

\section*{Related work}

Haanp\"a\"a computed minimum difference covers in abelian groups up
to order 127 and reports agreement with Wiedemann's cyclic computations
\cite[\S5]{Haanpaa}. An ordinary cyclic difference cover requires one
set to cover the internal differences. The two sets in the dihedral
problem can supply different rotations and must also cover the mixed
sums. The search found no earlier statement of Theorems~\ref{span}
and~\ref{finite} or of the constrained minimum in Theorem~\ref{order}.
Historical priority remains uncertain.

\section*{Concluding remarks}

The coset minimum is \(24\). A basis of size \(23\), if one exists,
must use a different rotation set and obey Table~\ref{tab:span}
on both components. The progression bounds leave that unrestricted
question open.

\section*{Verification}

The \href{https://github.com/troytsv/project-lemma/tree/dihedral-difference-bases-242-v1.0.5/problems/014-dihedral-difference-bases-242}{tagged source} includes the two finite searches, Lean contracts,
pinned library manifest and replay instructions.
The scripts \texttt{checks/check\_span.py} and \texttt{checks/check\_witness.py}
test the progression bounds and the polygon permutations, respectively.
\par\smallskip\noindent{\ttfamily\footnotesize
\def\tagaddress{https://github.com/troytsv/project-lemma/releases/tag/dihedral-difference-bases-242-v1.0.5}%
\href{\tagaddress}{\tagaddress}\par}

\paragraph{Contributions.} Troy Valiyaparampil directed the investigation. AI systems in OpenAI Codex selected the case of order 242, found the 24-element bases, proved the gap bound, implemented the searches, formalized the results in Lean and drafted the paper.

\raggedright
\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}